\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={One Coin-Flip Game Hides the Halting Problem in Its Parallel Repetition Exponent},
  pdfauthor={Dave Goel}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}
\title[A noncomputable parallel repetition exponent]{One Coin-Flip Game Hides the Halting Problem in Its Parallel Repetition Exponent}
\author{Dave Goel}
\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}
\raggedbottom

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25321200}{December 17, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/HHIUW.RXUCX}{mathpreprints.org/HHIUW.RXUCX}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Every finite classical multiplayer game of value less than one has a
winning probability that decays exponentially under parallel repetition.
We show that the best decay exponent can nevertheless be noncomputable.
There is a single finite classical game whose parallel repetition
exponent has the Turing degree of the halting problem. Every player
receives an independent fair bit and returns one bit. If $v_n$ is the
optimal probability of winning all $n$ copies in parallel, only the
requested precision for $\lim_{n\to\infty}(-\log_2 v_n)/n$ varies.
The first repetition length giving error at most $2^{-j}$ eventually
exceeds every computable function of $j$.
We recover permutations of the rounds from correlated data by
comparing two and three coupled draws, with error linear in the
entropy deficit. Separately, for games given by their finite tables,
no algorithm approximates this exponent within any fixed additive
error even for three players with independent uniform questions.
For four players the unique winning answer can be specified by a
permutation whose fourth iterate is the identity. This also holds
with one bit per question and answer and a variable number of players.
In all three uniform problems, approximation to any computable positive
rational error sublinear in total question length is Turing equivalent
to the halting problem.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.8}{6.6}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_noncomputable-parallel-repetition-exponent/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-17, 21:13 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25321200}{doi:10.5281/zenodo.25321200} (latest \href{https://doi.org/10.5281/zenodo.25321199}{25321199}) $\cdot$ \href{https://github.com/david44hello/paper_noncomputable-parallel-repetition-exponent/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.03670}{Hexagon 2612.03670}
\item \textbf{2026-12-23, 11:45 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25564317}{doi:10.5281/zenodo.25564317} $\cdot$ \href{https://github.com/david44hello/paper_noncomputable-parallel-repetition-exponent/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_noncomputable-parallel-repetition-exponent/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 46 of 50 checked statements are proved unconditionally (the parallel-repetition framework, deterministic-strategy sufficiency, supermultiplicativity, base and exponent limits, and extremality of~Section~1.1, the base bound and fixed-game finite-search, grouping, disjoint-copies, sublinear-error-transfer, cut-semidecidability, halting-oracle, and bisection lemmas of~Corollaries~1.3 and~1.4, right-action, rate-limit, and four-bit conflict-example lemmas of~Section~2, three-coloring, chain-terminal, two-bit Pinsker, secant, and parameter-choice lemmas of~Section~4, the rate-to-exponent conversion of~Theorem~1.1 and upper-estimate and length-existence steps of~Corollary~4.1, the abstract halting-non-RE decision step of~Sections~6.3 and~7.5, the equal-width valid-value, order-four involution, and binomial identities of~Sections~7.1--7.2, and the gate-count identities of~Corollary~7.1), and 4 (the final length-lower-bound step of~Corollary~4.1, the threshold arithmetic steps of~Sections~6.3 and~7.5, and the logarithmic interpolation inequality of display~7.2 in~Section~7.2) are proved from unformalized estimates established in the paper's own text: the finite-length error lower bound for Corollary~4.1, the halting and nonhalting bounds of~Section~6.2 for~Section~6.3, the winning-probability bounds of~Section~7.2 for display~7.2, and the amplified separation bounds of~Section~7.3 for~Section~7.5, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Theorems~1.1 and~1.2, Corollaries~1.3, 1.4, 4.1, and~7.1, Lemma~3.1, Proposition~5.1, Lemmas~5.2--5.4, uniform game-table computability, the game and rate constructions of~Sections~4--7, the unequal-width case of~Section~7.1, and the cited inputs are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction}

\begin{itemize}
\item Exponential decay is known for finite classical games of value
less than one. We give a single game in which the optimal exponent
is a noncomputable real. All questions are independent fair bits
and all answers are bits.
\item For games given as input, even approximation to a fixed additive
error is impossible for three players with independent uniform questions.
\item For four players this remains true when a reversible map of the
question tuple specifies the unique winning answer. With a variable
number of players, a single bit per question and answer suffices.
\item In the three uniform problems the impossibility already holds for
strategies that rearrange rounds separately at each bit position.
This gives a counting problem for copies of a single reversible
Boolean gate connected by wires.
\end{itemize}

\subsection{Games and exponents}
In a classical game $G$, each of $m$ players receives an independent
uniform element of $\{0,1\}^Q$ and returns an element of the same set.
An explicit finite Boolean table on all the questions and answers
specifies acceptance. In $n$ parallel rounds, the questions are drawn
independently afresh in each round. Each player sees that player's
entire string of $n$ questions and supplies $n$ answers, without
communication. They win if the table accepts in \emph{every} round.
Let $v_n(G)$ be the maximum winning probability. Deterministic
strategies suffice, since one can fix all coins independent of the
questions.

We also consider two restrictions. In the first, each player's function
on $\{0,1\}^{Qn}$ must be bijective. In the second, at each bit position
$b\in\{1,\ldots,Q\}$ the player must return the received $n$ bits at
that position in some fixed permuted order. Different players and
positions may use different permutations, chosen before seeing the
questions. This second restriction implies the first.

We restrict attention to games in which the identity strategies win on at least
one question tuple. In every model $v_n\ge 2^{-mQn}$, and concatenation
gives $v_{n+j}\ge v_nv_j$. Hence the following limits exist, with
logarithms throughout to base two,
\[
 \lambda(G)=\lim_{n\to\infty} v_n(G)^{1/n}
           =\sup_{n\ge 1}v_n(G)^{1/n},\qquad
 E(G)=-\log\lambda(G)=\inf_{n\ge1}\frac{-\log v_n(G)}{n}.
\]
Thus $E(G)$ is the largest $c$ for which $v_n(G)\le 2^{-cn}$ for every
$n$. We call $\lambda$ the base and $E$ the exponent. These quantities
always refer to the indicated strategy class.

\begin{theorem}\label{thm:fixed}
There exists a single finite classical game, with independent fair
one-bit questions and one-bit answers, whose parallel repetition
exponent and base have Turing degree $\mathbf 0'$. The same values
hold with strategies restricted to bijections. The identity strategies
win on at least one question tuple.
\end{theorem}

A real has Turing degree $\mathbf 0'$ if a halting oracle computes it
to arbitrary rational precision and conversely any oracle supplying
such approximations decides halting. In Theorem~\ref{thm:fixed} the
game is fixed. Only the requested precision varies. The proof handles
unrestricted and bijective strategies. It uses players who receive
all zeros on every win but may return a prescribed nonzero string.
Permuting the rounds alone cannot do this.
Corollary~\ref{cor:length} gives the corresponding lower bound for
the first length achieving a requested accuracy.
For the next result a fixed additive error is allowed while the game
varies.

\begin{theorem}\label{thm:main}
Fix any finite $B\ge0$. There is no algorithm which, given the game,
halts and returns a rational within $B$ of its classical parallel
repetition exponent. This holds separately for each of the following
classes.
\begin{enumerate}
\item Three players, with $Q$ part of the input.
\item Four players, with $Q$ part of the input. For every joint
question $x$ the unique winning answer is $F(x)$, where $F$ is a
permutation satisfying $F^4=\mathrm{id}$.
\item A variable number of players, with $Q=1$ and a permutation
$F$ as in the second assertion.
\end{enumerate}
All assertions hold for unrestricted strategies, for bijective strategies
and for the restriction to permutations of rounds at each bit position,
even with the identity promise above.
\end{theorem}

For two players our proof gives the impossibility under a bijectivity
restriction on just the first player, as well as with either restriction
on both players. See Section~\ref{subsec:two}. We obtain no conclusion
for unrestricted two-player games.

\begin{corollary}\label{cor:base}
In each case of Theorem~\ref{thm:main} there is no uniform algorithm to
approximate $\lambda(G)$ to arbitrary positive rational accuracy.
There is also no uniform procedure producing convergent certified upper
bounds for $\lambda(G)$, or convergent certified lower bounds for $E(G)$.
\end{corollary}
\begin{proof}
The effective lower bound $2^{-mQ}$ on $\lambda$ lets one pass from
arbitrary precision for the base to arbitrary precision for its
logarithm. For instance an absolute error at most $2^{-mQ-3}$ on the
base and rounding the logarithm within $1/4$ give error less than one
on the exponent. At each finite length exact optimization is a finite
search. Taking successive maxima of rational lower approximations to
the roots gives lower bounds converging to the base, and the same
argument gives upper bounds converging to the exponent. With bounds
also in the other direction one could stop when the gap is small.
\end{proof}

In particular there is no computable bound, in terms of the game and
a desired precision, on how far one must search for a length with
normalized log value within that precision of its limit. For the game
of Theorem~\ref{thm:fixed}, even a bound depending on precision alone
would compute the exponent by finite search.

\begin{corollary}\label{cor:degree}
Let $s=mQ$ be the total number of question bits per round. For every
computable $e\colon\mathbb N_{>0}\to\mathbb Q_{>0}$ with $e(s)=o(s)$,
estimating the exponent to additive error $e(s)$ is Turing equivalent
to the halting problem in each case of Theorem~\ref{thm:main}.
The same conclusion holds for the restricted two-player cases above.
Here every oracle returning any admissible rational on each promised
input computes the halting problem. Conversely a halting oracle
can produce admissible rational answers uniformly. We require no
particular rounding rule.
\end{corollary}
\begin{proof}
Any oracle returning a rational within the indicated error can be
used for error at most one. For a fixed number of players group $u$
rounds into one, concatenating the questions and answers and requiring
all $u$ tests to pass. This scales $s$ by $u$ and takes the permutation
predicate, when present, to its Cartesian power. At length $n$, an
unrestricted or bijective strategy is precisely one of the same kind
at length $un$ for the original game, so the exponent scales by $u$.

For permutations of rounds at each bit position, strategies on grouped
inputs may only permute rounds within each of the $u$ places. Thus
their optimum is bounded above by that at length $un$. Conversely
playing an optimal length-$n$ strategy separately at each place gives
success probability $v_n^u$. Taking normalized logarithms and passing
to the limit again gives exactly $u$ times the original exponent.

For the one-bit class, instead take $u$ disjoint groups of players,
one copy of the game per group. The predicate requires all copies to
win, again preserving the fourth-power property. For deterministic
strategies the $u$ win events are independent, so the optimum is
exactly $v_n^u$ in each model. All constructions preserve the identity
promise. Search for $u$ with $e(us)/u<1$ and divide the oracle answer
by $u$. The halting reductions in Sections~\ref{sec:three}
and~\ref{sec:permutation} use only such a bounded-error oracle.

Conversely $E(G)<r$ for rational $r$ is semidecidable. Search for $n$
with $v_n>2^{-nr}$, using exact finite optimization and integer powers
to compare. A halting oracle decides each such question. Bisection on
$[0,s]$ gives any prescribed positive rational accuracy.
\end{proof}

\subsection{Background and proof outline}
The exponential decay theorem for expanding multiplayer games
\cite{DHVY} covers independent questions. General exponential decay
for finite classical games of value less than one is proved in
\cite{BM,Gemini}, see also \cite{MittalExpo}. A positive decay bound
can coexist with the impossibility of computing the best exponent.
Mittal \cite{Mittal} relates repeated games to extremal problems on
sets of words, with growing or infinite answer alphabets for several
exact realizations. Here every game has one fixed finite table for
all repetition lengths.

We use two ways of encoding permutation actions in the rounds.
For Theorem~\ref{thm:fixed} our starting point is a single Boolean
test of halting degree from the work on a fixed interference channel
\cite{OK}. There, two independent messages generate raw data and
masks selecting some of these data. In a game the corresponding
strings can be dependent on the set of wins. Section~\ref{sec:noise}
controls this dependence by coupling draws of the masks. Matching
the second moments makes each output nearly linear in normalized
input increments. Matching the third moments singles out individual
addresses. A weak correlation confined to missing addresses then
bounds their number. Section~\ref{sec:fixed} uses the result to
transfer the exact supremum of a return test to a game exponent.

For Theorem~\ref{thm:main} we use Peng's finite-action test and method of matching
selected data by short descriptions \cite{Peng}. Peng uses the method
to prove noncomputability results for multiuser channels. We need to
recover an action when very few players must enforce all its relations.
The intermediate problem is to find many words on which the two
columns in each of two pairs of tables determine one another. Each
determination may use all rounds, with no bound on its complexity.

The first pair carries auxiliary data. In the second, full readings of
these data are mixed with partial polynomial evaluations. Four suitably
different partial readings span a slot, whereas two have zero
intersection. This separates the slots read in full. We then compare
two masks having identical errors to resolve very small differences of
dimension. The dimensions recover the local views needed by the test.
Section~\ref{sec:pilot} gives this argument. Section~\ref{sec:three}
uses a variable number of free question bits to dispense with one
direction of determination. Section~\ref{sec:permutation} gives the
reversible map and the binary construction.

\section{Finite actions and pairs of tables}\label{sec:prelim}

Fix $d\ge1$ generators and their formal inverses. We write $W_h$ for
the reduced words of length at most $h$, including the empty word $e$.
A finite action assigns a permutation of a finite nonempty set to each
generator. Follow a word $w$ from $i$ in written order, using inverse
permutations for inverse letters, and write $iw$ for the endpoint.
Thus $i(uv)=(iu)v$. A return test consists of $z$ specified words and
a Boolean predicate of the $z$ bits $[iw=i]$. Choose $h\ge2$ large
enough to include every tested word. The failure fraction is the
fraction of points where the predicate is false.

\begin{lemma}[Finite-action gap {\cite[Lemma 2.1]{Peng}}]\label{lem:gap}
A Turing machine effectively gives a return test. If it halts,
some finite action passes everywhere. Otherwise there is a number
$\xi>0$ such that every finite action fails on at least a fraction
$\xi$ of its points.
\end{lemma}
Peng uses left actions. Reversing the order of letters in each tested
word translates that convention to ours. To recall the deduction,
\cite[Theorem 2.31]{BCV} supplies a tailored game with a perfect
Z-aligned permutation strategy commuting along edges in the halting
case and synchronous quantum value strictly less than $1/2$ otherwise. If the
maximum answer length is zero, the unique answer determines the
value by finite enumeration, so use a constant test accordingly.
Otherwise \cite[Definition 7.1 and Theorem 7.3]{BCLV} gives a
subgroup test with a perfect finitely described strategy in the
first case. Success tending to one for such strategies in the
second case would force quantum value one. Each strategy of this
kind samples the stabilizer of a uniform point in a finite action.
Expanding the bounded samplers and conjoining the supported
challenges gives a single predicate on return bits. It preserves
perfection and can only decrease success. We do not need a numerical
value for $\xi$. All our nonhalting searches run over effective
parameters and need only eventual separation on each fixed machine. In
the proofs we may replace any finite error bound $B$ by an integer
upper bound hard-coded in the proposed decision procedure.

\begin{definition}\label{def:tables}
On a finite nonempty alphabet $\mathcal A$, take a list of pairs
$(P_i,Q_i)$ of maps to finite sets. Assume that the joint evaluation
of all maps is injective. On a family of words in $\mathcal A^n$,
write $P_i\longrightarrow Q_i$ if any two words agreeing on the
entire $P_i$ column also agree on the entire $Q_i$ column. Here
each map is applied separately at every position. In the symmetric
table problem an allowed family satisfies
$P_i\longleftrightarrow Q_i$ in both directions for every pair.
Let $M_n$ be the largest size of an allowed family. Its rate is
\[
            R=\sup_{n\ge1}\frac{\log M_n}{n}
             =\lim_{n\to\infty}\frac{\log M_n}{n}.
\]
The equality follows from $M_{n+j}\ge M_n M_j$ by concatenation.
If a construction produces an empty alphabet, we set $M_n=0$ for
$n\ge1$ and $R=-\infty$, and handle this case before constructing
the associated game.
\end{definition}

A distinction from ordinary graph capacity is useful. For each pair
of binary tables, a one-letter conflict means agreement on one bit
and disagreement on the other. A conflict of words requires a
\emph{fixed} column to agree everywhere and its partner to differ
somewhere. The strong power of the one-letter conflict graph instead
requires conflict or equality in each separate position. For instance,
pair four bits consecutively and compare two rounds of all zeros
with the rounds $1000,0100$. This is an edge of the strong square but
there is no column conflict. Compared with the all-zero word,
the rounds $1000,0011$ give a column conflict but no edge of the
strong square. Thus the reduction does
not settle computability of the Shannon capacity of a finite graph.

\section{Matching masks under a joint law}\label{sec:noise}

We now prepare for the construction of a \emph{single} game.
The control of errors must be linear in the entropy loss. In particular,
we cannot charge even a small fixed number of bits per round. We use
the idea of matching subwords from \cite[Section 3]{OK}. A complication
is that we will put the uniform law on winning strings. Even though
the questions start independent, the masks and the strings they select
from can be dependent under this law. We use correlations between two
and three draws to find a permutation that may depend on the raw strings.
All entropies and divergences are in bits.

\begin{lemma}\label{lem:noise}
Let $R$ be a finite random variable, and let $V,U\in\{0,1\}^n$
be functions of $R$. Let $T$ be another finite random variable.
For each of a finite nonempty list of types $a$, let $A^a,B^a$ be
subsets of $[n]$ determined by $T$. Suppose that
\[
 n-H(V),\quad n-H(U),\quad I(R;T),\quad n-H(A^a\mid R)
        \quad\text{are all at most }D.
\]
At fixed $T$, suppose that $V_{A^a}$ and $U_{B^a}$ determine one
another on the conditional support for each $a$. Subscripts denote
subwords. Then there is a permutation $\pi_R$ of $[n]$, determined by
$R$, such that for every type
\[
       \mathbb E\,|B^a\triangle\pi_R^{-1}(A^a)|\le K D
\]
with an absolute constant $K$.
\end{lemma}

\begin{proof}
We use signs $+1$ for membership and $-1$ for nonmembership.
Write $X^a,Y^a$ for the sign vectors of $A^a,B^a$.

\paragraph{\textbf{Comparisons on a common conditional law.}}
Take $r=2$ or $3$ copies of $T$, coupled in any way with the same
$R$, preserving each marginal $(R,T)$. Use any one type per copy,
possibly repeated, and suppress the types in the notation. Put
$\mathcal T=(T^1,\ldots,T^r)$. Then
\begin{equation}\label{eq:noise-comparison}
 \mathbb E\left|\sum_{i=1}^n\prod_{j=1}^r X_i^j
             -\sum_{i=1}^n\prod_{j=1}^r Y_i^j\right|
      \le C_1\big(D+I(R;\mathcal T)\big).
\end{equation}
Indeed fix $\mathcal T$ and work under this one conditional law of
the raw strings. The two selected subwords for each copy still
determine each other. Indeed the support of $R$ given the whole
tuple is contained in its support given each single copy, by the
preserved marginals. The same determination holds for unions over any
subcollection, by assembling the separate answers. Write $d_V,d_U$
for the deficits from $n$ of the two raw entropies on this law.
The entropy of a subword lies between its length minus the corresponding
deficit and its length. Thus corresponding unions differ in size by
at most $d_V+d_U$. Inclusion and exclusion give the same bound up
to an absolute factor for intersections and hence for sums of products
of signs. On averaging, each deficit is at most $D+I(R;\mathcal T)$.
Here only the copies have been conditioned on. The raw data remain
random under their conditional law.

\paragraph{\textbf{Coupled draws.}}
Now fix $R$ temporarily. To generate a draw of a given type, generate
its input sign string $X$ in order, and finally draw $T$ conditionally
on $R,X$. At step $i$ let $\mu_i$ be the conditional mean of $X_i$
given the preceding signs and $R$. Call the step good if
$|\mu_i|\le 1/2$. Put
\[
 S_i=\frac{X_i-\mu_i}{\sqrt{1-\mu_i^2}}
       \ \text{if }|\mu_i|<1,\qquad S_i=0\ \text{otherwise},
 \qquad W_i=\mathbf1_{\mathrm{good}} S_i .
\]
The entropy chain rule and Pinsker's inequality imply, restoring the
expectation over $R$, that
\begin{equation}\label{eq:noise-bias}
              \sum_i\mathbb E\mu_i^2=O(D)
\end{equation}
for every type. We have $|W_i|\le\sqrt3$ and each $W_i$ has
conditional mean zero.

Generate all copies in parallel. At step $i$ multiply the product
of their own next-sign laws, given their respective pasts and $R$, by
\begin{equation}\label{eq:noise-density}
             1+\theta_i\prod_{j=1}^r W_i^j .
\end{equation}
Here $0\le\theta_i\le\rho=1/16$ may depend on $R$ and $i$.
This is a nonnegative probability density preserving all proper
subcollections as independent draws given $R$. Finally generate the
remaining data of the copies independently given $R$ and their own
input strings. In particular when $r=3$ the copies are pairwise
independent given $R$.

For any fixed $\theta_*\in[0,\rho]$ this construction satisfies
\begin{equation}\label{eq:noise-info}
      I(R;\mathcal T)\le C_2\left(D+\sum_i
                 \mathbb E(\theta_i-\theta_*)^2\right).
\end{equation}
To see this, compare the sign process with independent steps having
mass $2^{-r}(1+\theta_*\prod_j x_j)$ at sign tuple $x$. This reference
assigns every tuple mass at least $2^{-r}(1-\rho)$. If every step
in the tuple is good, each atom differs from the reference by at most
$O(\sum_j|\mu_i^j|+|\theta_i-\theta_*|)$ by bounded derivatives on the
indicated compact box. The divergence is bounded by a constant times
the sum of the squared differences by the chi-squared bound. If any
step is bad, including $|\mu_i^j|=1$, the divergence is bounded by
an absolute constant, absorbed by
$O\big(\sum_j(\mu_i^j)^2\big)$. Apply the chain rule and \eqref{eq:noise-bias}.
For the remaining data take as reference the independent product of
the marginal laws of each $T$ given its $X$ alone. The additional
mean divergence is $\sum_j I(R;T^j\mid X^j)\le rD$ since $X^j$ is a
function of $T^j$. Mean divergence from a fixed reference bounds mutual
information, proving \eqref{eq:noise-info}.

\paragraph{\textbf{The input moments.}}
With $\theta_i=\rho$ throughout, for any choice of types we have
\begin{equation}\label{eq:noise-moments}
         \mathbb E\sum_i\prod_j X_i^j=\rho n+O(D),
   \qquad \mathbb E\sum_i\prod_j Y_i^j=\rho n+O(D).
\end{equation}
Indeed at each step the conditional input moment is
$\prod_j\mu_i^j+\rho\prod_j(\mathbf1_{\mathrm{good}}^j
\sqrt{1-(\mu_i^j)^2})$. Its difference from $\rho$ is
$O(\sum_j(\mu_i^j)^2)$, and we use \eqref{eq:noise-comparison}
and \eqref{eq:noise-info} for the output.
With $\theta_i=0$ and two copies of the same type, the same reasoning
gives
\begin{equation}\label{eq:noise-means}
       \sum_l\mathbb E\big(\mathbb E[Y_l\mid R]\big)^2=O(D)
\end{equation}
for each type.

\paragraph{\textbf{Martingale coefficients.}}
Work at fixed $R$. For any real $f(T)$ write
\[
 m_f=\mathbb E[f\mid R],\qquad
 d_i(f)=\mathbb E[f S_i\mid R,X_{<i}],\qquad
 b_i(f)=\mathbf1_{\mathrm{good}} d_i(f),\qquad
 c_i(f)=\mathbb E[b_i(f)\mid R].
\]
The martingale increment of the prediction of $f$ is $d_i(f)S_i$
because a centered function of a binary variable spans at most one
dimension. Thus $\sum_i\mathbb E[d_i(f)^2\mid R]\le
\operatorname{Var}(f\mid R)$, including deterministic steps where
$d_i(f)=0$. For our coupling, with $f_j$ applied to copy $j$,
\begin{equation}\label{eq:noise-mart}
 \mathbb E\left[\prod_j f_j\mid R\right]
 =\prod_j m_{f_j}+\sum_i\theta_i
        \mathbb E\left[\prod_j b_i(f_j)\mid R\right].
\end{equation}
Indeed multiply the individual martingales. On taking the conditional
expectation of their product at the next step only the term with
all increments contributes to the change, by \eqref{eq:noise-density}.
The extra data at the end are independent given the sign strings and
$R$. For two copies Cauchy--Schwarz in \eqref{eq:noise-mart} therefore
bounds absolute covariance at fixed $R$ by $\rho$ times the product
of the standard deviations, for \emph{any} functions of the two draws.

Take two copies of the same type with $\theta_i=\rho$ and
$f=Y_l$. Write $m_l=m_f$, $b_{li}=b_i(f)$ and $c_{li}=c_i(f)$.
The covariance bound applied to the two copies of $b_{li}$, together
with the variance bound on the increments, yields
\[
 \mathbb E[Y_l^1Y_l^2\mid R]
 \le m_l^2+\rho\sum_i\left(c_{li}^2+
                      \rho\operatorname{Var}(b_{li}\mid R)\right),
 \qquad
 \sum_i\left(c_{li}^2+\operatorname{Var}(b_{li}\mid R)\right)\le1-m_l^2 .
\]
Summing and using \eqref{eq:noise-moments}--\eqref{eq:noise-means} gives
\begin{equation}\label{eq:noise-linear}
 \mathbb E\sum_{l,i}\operatorname{Var}(b_{li}\mid R)=O(D),\qquad
 \mathbb E\sum_{l,i}c_{li}^2\ge n-O(D).
\end{equation}
With two different types $a,a'$ we may thus replace the expectation
of the coefficient product in \eqref{eq:noise-mart} by the product
of the means at summed expected absolute cost $O(D)$ by Cauchy--Schwarz.
By \eqref{eq:noise-moments} their coefficient matrices satisfy
\begin{equation}\label{eq:noise-common}
      \mathbb E\sum_{l,i}(c^a_{li}-c^{a'}_{li})^2=O(D)
\end{equation}
since their expected inner product is at least $n-O(D)$ and their
squared norms are at most $n$.

\paragraph{\textbf{One address per output.}}
Choose a reference type. For three draws of that type with
$\theta_i=\rho$, apply \eqref{eq:noise-mart} to the same output bit.
The product of the three coefficients has conditional expectation
$c_{li}^3$ up to $O(\operatorname{Var}(b_{li}\mid R))$.
Indeed the terms with one or two centered factors vanish by pairwise
independence and the remaining term has this bound by Cauchy--Schwarz
on two factors, bounding the third centered factor by two.
Here $|b_{li}|\le1$ by conditional Cauchy--Schwarz for $Y_l,S_i$.
Equations~\eqref{eq:noise-moments},
\eqref{eq:noise-means} and \eqref{eq:noise-linear} now give
\[
                 \mathbb E\sum_{l,i} c_{li}^3\ge n-O(D).
\]
For each row let $j(l)$ maximize $c_{li}$, breaking ties deterministically.
The sum of cubes in that row is at most $\max(0,c_{l,j(l)})$ since
the sum of squares is at most one. Even for a negative row maximum,
\[
    1-c_{l,j(l)}\le2\big(1-\max(0,c_{l,j(l)})\big),
\]
because $|c_{l,j(l)}|\le1$. Also the off-address sum of squares
is at most $1-c_{l,j(l)}^2\le2(1-c_{l,j(l)})$. Consequently
\begin{equation}\label{eq:noise-address}
    \mathbb E\sum_l(1-c_{l,j(l)})=O(D),\qquad
    \mathbb E\sum_l\sum_{i\ne j(l)}c_{li}^2=O(D).
\end{equation}

\paragraph{\textbf{Missing addresses.}}
Let $M=M(R)$ be the input positions missed by $j$. Couple two copies
of the reference type with $\theta_i=\epsilon\mathbf1_{i\in M}$
for a small constant $\epsilon\in(0,\rho]$. By
\eqref{eq:noise-info} with $\theta_*=0$ the information cost is
$O(D+\epsilon^2\mathbb E|M|)$ with an absolute constant independent
of $\epsilon$. The input moment sum is $\epsilon\mathbb E|M|+O(D)$
by the calculation for \eqref{eq:noise-moments}. The output moment
sum is $O(D)$ by \eqref{eq:noise-mart} and \eqref{eq:noise-means},
since by \eqref{eq:noise-linear} and \eqref{eq:noise-address} the
expected sum of the squared coefficients $b_{li}$ on missed columns
is $O(D)$. From \eqref{eq:noise-comparison},
\[
              \epsilon\mathbb E|M|\le C_3D+C_1C_2\epsilon^2\mathbb E|M|.
\]
Here $C_3$ is absolute. Choose $\epsilon$ with $C_1C_2\epsilon<1/2$.
Thus $\mathbb E|M|=O(D)$.
Redirect one surplus copy of an address to each missing address,
using a fixed ordering, to get a permutation $\pi_R$.

\paragraph{\textbf{Returning to the sign bits.}}
For every type, the expected squared distance of its coefficient
matrix to the permutation matrix with rows $e_{\pi_R(l)}$ is $O(D)$
by \eqref{eq:noise-address}, the redirections and \eqref{eq:noise-common}.
Using \eqref{eq:noise-linear} as well gives
$\mathbb E\sum_l(1-c^a_{l,\pi_R(l)})=O(D)$ by expanding that square.
Since $c^a_{li}=\mathbb E[Y_l^a W_i^a\mid R]$ and
$\mathbb E[(W_i^a)^2\mid R]\le1$, the expected sum of squared
differences between $Y_l^a$ and $W_{\pi_R(l)}^a$ is $O(D)$.
The squared distance between the input sign and $W_i$ has conditional
mean $O(\mu_i^2)$, by the definition on good and bad steps.
Sum using \eqref{eq:noise-bias} and bijectivity. The expected number
of sign errors is $O(D)$ as required.

\paragraph{\textbf{An explicit bound.}}
For definiteness $K=2^{80}$ suffices. Here are loose bounds to track
the constants. In \eqref{eq:noise-comparison} take $C_1=2^9$ since
expanding the product of signs and then the intersections uses total
absolute coefficient at most $5^r$. In \eqref{eq:noise-bias} use
$2D$. In \eqref{eq:noise-info} take $C_2=2^{12}$. Indeed on good
steps the tilted atom times $2^r$ is
\[
 \prod_j(1+x_j\mu_i^j)
   +\theta_i\prod_j\left(x_j\sqrt{1-(\mu_i^j)^2}\right).
\]
Its deviation after this scaling is at most
$3\sum_j|\mu_i^j|+|\theta_i-\theta_*|$. The chi-squared bound divided
by $\ln 2$ gives divergence at most
$128(\sum_j(\mu_i^j)^2+(\theta_i-\theta_*)^2)$, also valid for bad
steps whose divergence is at most four.

In units of $D$, both moment errors in \eqref{eq:noise-moments}
and the sum in \eqref{eq:noise-means} are at most $2^{23}$.
Dividing twice this bound by $\rho(1-\rho)$ gives at most $2^{29}$
for each of the variance sum and squared-norm deficit in
\eqref{eq:noise-linear}. Thus $2^{32}$ suffices for
\eqref{eq:noise-common} and for the deficit in the sum of cubes
(the centered triple costs at most twice the variance sum before
multiplication by $\rho$). Use $2^{33},2^{34}$ respectively in
\eqref{eq:noise-address}. With $\epsilon=2^{-25}$ the output
moment sum on the missed-column test is at most
$(2^{23}+\epsilon(2^{34}+2^{29}))D$. The comparison costs at most
$2^{22}D+2^{21}\epsilon^2\mathbb E|M|$. Absorbing gives
$\mathbb E|M|\le2^{60}D$. Each redirection changes squared distance
between address matrices by two per changed row. The squared
triangle inequality now gives at most $2^{64}D$ for the expected
squared matrix distance in the preceding paragraph. Since the last
sign-to-increment squared error is at most $4\mu_i^2$ in conditional
mean, the stated $K$ follows.
\end{proof}

\section{One fixed game}\label{sec:fixed}

We prove Theorem~\ref{thm:fixed}. Only the requested accuracy varies.
The predicate in this theorem is
general. We use the following result of \cite[Corollary 2.2]{OK}.
There is one fixed Boolean return test on three generators for which
\[
       \beta=\sup_{\text{finite actions}}
          \frac{\#\{\text{points passing the test}\}}
               {\#\{\text{points}\}}
\]
has Turing degree $\mathbf 0'$. As before write words in traversal
order. We can omit empty words by setting their return bits to one.
Our game construction works for any fixed Boolean return test.

\subsection{The question and answer bits}
Let the number of generators be $d$ and the number of tested words
be $z$. All players receive independent uniform bits. We specify
the conditions for acceptance, including restrictions on the
questions. Every bit position below belongs to a separate player
unless we refer to an already named bit. A pair of players required to
\emph{swap} must each answer with the other's question bit.

\begin{enumerate}
\item For each positive generator $g$ use two players with questions
$V_g,U_g$ required to swap. A further player with question $X_g$
returns a bit $Y_g$.
\item For each tested word $w$ use a probe bit $T_w$ as a question
with its answer required to copy it. Use a further player required
to receive zero and returning a bit $b_w$ declaring movement, so
the declared return bit is $1-b_w$.
\item For each $w$ form two chains of entries. One starts at $T_w$
and has binary entries. The other starts at a freely reported color
and has entries from $\{0,1,2\}$ coded by two bits. Each chain
has one new entry per step of $w$, processing its letters from last
to first. Each new binary entry is an answer to a separate question
required to equal $T_w$. Each color bit, including at the start,
is an answer to a question required to equal zero. Require valid
encodings of all colors.
\item For each positive generator $g$ list the pairs of bits $(C,Z)$
given by a step of $g$ in any chain, with $C$ its preceding bit
and $Z$ its next bit. For a step of $g^{-1}$ interchange the roles.
Include the two bits of a color separately. Add the pair $(0,0)$
to each list. For \emph{every} pair in the list use two more players,
required to swap. Require their questions to equal, respectively,
\begin{equation}\label{eq:fixed-mask}
          V_g(X_g\oplus C),\qquad U_g(Y_g\oplus Z),
\end{equation}
where multiplication is AND and $\oplus$ is XOR.
\end{enumerate}

The following scoring rule uses probes and colors as in
\cite[Section 5]{OK}. Let $s$ be the Boolean predicate on the
declared return bits. Put $F_{\rm err}=1$ if for some $w$ either
\begin{itemize}
\item $b_w=0$ but the terminal probe differs from its start, or
\item $b_w=1$ but the terminal color equals its start.
\end{itemize}
Otherwise put $F_{\rm err}=0$. Set $\omega=s-8F_{\rm err}$. Choose a sufficiently large
fixed integer $q>8$ as specified below. Additional players,
one per bit, carry the fixed-length binary encoding of an integer
in $[0,q]$ and must copy their questions. Reject excess encodings.
Require the encoded integer to be strictly less than $q+\omega$.
This completes the finite table. All zero questions and answers
work, with zero encoding color zero.

\subsection{Counting honest wins}
Write $m$ for the total number of players and $M_n$ for the optimum
winning count at length $n$. Put $\delta=\log(1+1/q)$. We claim
\begin{equation}\label{eq:fixed-rate}
    \sup_n n^{-1}\log M_n=2d+z+\log q+\delta\beta.
\end{equation}

Take an action on $n$ points. For each $g$ let $P_g$ be its permutation
of positions. Choose all $V_g,X_g,T_w$ freely. Set $U_g=V_g\circ P_g$
and $Y_g=X_g\circ P_g$. Declare all movements truthfully.
For each $w$ assign three colors so every moved point has a color
different from its image under $w$. This is possible separately on
each cycle. In a chain, a step for $g$ takes a string $C$ to
$C\circ P_g$ and an inverse step uses $P_g^{-1}$. Because we process
the letters in reverse order, the terminal string at $i$ is the
starting string at $iw$. Thus $F_{\rm err}=0$ everywhere.

These choices can be realized by local strategies. Each probe report
is its own received string permuted. Every report on a constant
question specifies a single answer string there and extends to a
bijection. The two strings in \eqref{eq:fixed-mask} are transports of
one another by the fixed permutation $P_g$, so the swap needs only
this permutation and its inverse. All the required question bits are
now set except the bonus bits. Each passing position allows $q+1$
bonus choices and every other position allows $q$. These choices and
the $(2d+z)n$ free bits give distinct winning questions. Taking the
supremum proves the lower bound even with bijective strategies.

\subsection{An upper bound for arbitrary strategies}
Fix deterministic strategies with a nonempty winning set and take its
uniform law. Use the same symbols for strings as for their entries.
Write $R=(V_g)_g$, $T=((X_g)_g,(T_w)_w)$ and let $J$ be the bonus
string. On the winning set $U_g$ and $V_g$ determine one another.
All declarations and color reports are fixed, since their questions
are zero strings. All probe reports are functions of the probe
strings alone. All $Y_g$ are functions of $T$. Consequently $R,T,J$
specify the entire winning question string. Put
\[
       D=(2d+z)n-H(R,T)\ge0 .
\]
By subadditivity, $n-H(V_g)=n-H(U_g)\le D$ and $I(R;T)\le D$.
For each pair $(C,Z)$ in the list of $g$ form the masks with bits
$X_g\oplus C$ and $Y_g\oplus Z$. Each is determined by $T$.
The first has conditional entropy at least $n-D$ given $R$.
Indeed replacing $X_g$ by $X_g\oplus C$ in $T$ is invertible since
the probe chain starts at the question bit $T_w$ itself and each
later probe entry is an answer to that same bit string. Hence $C$
uses only probes and fixed data. Charge the remaining bits literally. At fixed $T$ the two selected subwords of $V_g,U_g$
determine each other by the two swap strategies on
\eqref{eq:fixed-mask}, since the omitted positions just contain zeros
in those questions.

Apply Lemma~\ref{lem:noise} once per generator. This gives permutations
$P_g$ determined by $R$ alone. Writing $d_H$ for unnormalized Hamming
distance, each pair satisfies
\[
   \mathbb E\,d_H(Y_g\oplus Z,(X_g\oplus C)\circ P_g)=O(D).
\]
Subtract the relation for $(0,0)$ to obtain
$\mathbb E\,d_H(Z,C\circ P_g)=O(D)$. Reindex inverse steps.
In both chains replace the terminals by the true transports of
their starting strings under this action. The expected number of
positions affected over all chains is $O(D)$ by the triangle
inequality, since every step permutes positions and the test is fixed.
All constants here and below are independent of $q,n$ and the
strategies. Write $\omega_i^*$ for the score with these corrected
terminals and the original declarations. The sum of the expected
scores changes by at most $O(D)$.

Fix $R$ for the moment. The action and the declarations are now
fixed. At each point with any wrong declaration choose the first
wrong word, in a fixed ordering. If it falsely declares movement,
the corrected color check fails with certainty. If it falsely
declares return, the probe comparison is between two distinct
coordinates $T_w(i),T_w(iw)$. Its probability of disagreement
is at least $1/4$ unless the two-bit entropy deficit at this $R$
is at least $1/16$, by Pinsker's inequality. Each probe coordinate
is used at most twice among the chosen comparisons, since every
word acts as a permutation. The sum of these deficits is at most
twice the deficit of the whole probe string at this $R$. Indeed,
order the bits, expand each pair by the chain rule, and condition
each bit on all preceding bits for an upper bound on the deficit.
The expected full probe deficit is at most $D$. Thus the expected
number of exceptional points is at most $32D$.

At a wrong declaration outside those exceptions the conditional
expected penalty is at least $2$, exceeding the maximum possible
gain of one. At a point with no wrong declaration the reported
Boolean value is the true one, so $\omega_i^*\le s_{\rm true}(i)$
where $s_{\rm true}(i)$ is the test result on the actual action.
A failed color check can only lower the score. Each action has mean true value
at most $\beta$. Consequently there is a fixed $K_*$ with
\begin{equation}\label{eq:fixed-score}
                  \mathbb E\sum_i\omega_i\le n\beta+K_*D .
\end{equation}
For integers $-8\le h\le1$, concavity gives
$\log(q+h)\le\log q+\delta h$ by the secant through $q,q+1$.
Since $\omega_i$ is determined by $T$ on the winning set, we obtain
\[
\begin{aligned}
 H(R,T,J)&\le (2d+z)n-D+\mathbb E\sum_i\log(q+\omega_i)\\
         &\le n(2d+z+\log q+\delta\beta)-(1-\delta K_*)D .
\end{aligned}
\]
If $L_*$ is the sum of the tested word lengths, there are $3L_*$
binary chain steps. Subtracting the zero-offset relation costs at most
$2KD$ in expected errors per step. Each corrected position changes
the reward by at most nine. Thus $K_*=32+54L_*K$ suffices.
Take $q=2^{90}(L_*+1)$, so $\delta K_*<1$ by
$\delta\le2/q$. The left side of the last entropy inequality is the
log winning count. This proves \eqref{eq:fixed-rate}.

The exponent equals $m-(2d+z+\log q+\delta\beta)$. Its degree is
therefore that of $\beta$, since the constants are computable and
$\delta>0$. The same holds for the base by the effective positive
lower bound. This proves Theorem~\ref{thm:fixed}.

\begin{corollary}\label{cor:length}
For the game in Theorem~\ref{thm:fixed}, put
\[
 L(j)=\min\{n\ge1:-(\log v_n)/n\le E+2^{-j}\}.
\]
For unrestricted or bijective strategies, $L(j)$ eventually exceeds
every total computable function $f:\mathbb N\to\mathbb N_{>0}$.
\end{corollary}
\begin{proof}
In the proof of \cite[Corollary 2.2]{OK} the value $\beta$ is
$(\mathcal V+1024)/(1025\cdot103)$ for the number $\mathcal V$ of
\cite[Theorem 2.1]{OK}. Thus our exponent has the form
$E=a_0-b_0\mathcal V$ with computable $a_0,b_0$ and $b_0>0$.
For any total computable positive integer function $f$, let
$u_j$ be the minimum of $-(\log v_n)/n$ up to $f(j)$.
It is uniformly computable by finite search and $u_j\ge E$.
By \cite[Lemma 7.1]{OK} any uniformly computable sequence of lower
estimates of $\mathcal V$ eventually has error greater than any
prescribed positive sequence tending to zero with a computable
modulus of convergence. Apply this to
$(a_0-u_j)/b_0$ and $2^{-j}/b_0$. Hence $u_j-E>2^{-j}$ eventually,
which gives the result.
\end{proof}

\section{Two pairs of tables from polynomial evaluations}\label{sec:pilot}

Fix a return test as in Lemma~\ref{lem:gap}. Write $d\ge1$ for the number
of positive generators, $z$ for the number of tested words, and $W_h$ for
the reduced words of length at most $h$, including the empty word $e$.
Take $h\ge2$ at least the maximum tested length. We use traversal order
and freely reduce all products. All logarithms in this section are binary.

We construct two pairs in the sense of Definition~\ref{def:tables}.
The first requires a bijection between the realized values of two
arrays of auxiliary strings, called pilots. The second compares linear
measurements of those arrays. A control symbol chooses between a full
reading of a slot and a partial reading whose dimension encodes the
generator and a whole local view. At high rates the full readings occur
on sparse sets that we shall call masks. First we show that one
permutation carries the input masks to the output masks up to a small
fraction of errors. Then we must distinguish dimensions whose relative
spacing is much smaller than that error bound.
We use interpolation for the first task. For the second we compare
two sets of full slots having \emph{the same} location errors, so the
errors cancel.

\subsection{The alphabet and the tables}\label{subsec:pilot-tables}
Take a sufficiently large integer $k$, and put
\[
 \mathcal W=W_h\cup\bigcup_{s=1}^d sW_h .
\]
A letter contains $k$-bit strings $Y_w$ for $w\in\mathcal W$. Write
\[
 T=Y_e,\qquad U=(Y_w)_{w\in W_h},\qquad U_s=(Y_{sw})_{w\in W_h}.
\]
Require the return predicate to hold when a tested word $w$ is declared
to return exactly when $Y_w=T$. These are the only restrictions on $Y$.
Let $c_0=|\mathcal W|$.

Use $t=k^{20}$ copies per generator, indexed by $a\in\{1,\ldots,t\}$.
Number the triples $(s,a,u)$, with $u$ any possible tuple of $|W_h|$
strings of $k$ bits, by distinct integers $i(s,a,u)$ from $1$ to
$m=dt\,2^{k|W_h|}$. Define
\[
 \begin{gathered}
 q=2^{\lfloor\log k\rfloor},\qquad b=m^{20},\qquad L=100m^8,\qquad
 \ell=b+\lceil\log L\rceil,\qquad P=L\ell,\\
 r(s,a,u)=30m^8+m^7 i(s,a,u).
 \end{gathered}
\]
Here $q$ is a power of two, so $q/2$ is an integer for $k\ge2$.
Throughout this construction and its applications in the next two
sections, $O(\cdot)$ and $o(\cdot)$ refer to $k\to\infty$ for a fixed
return test. Lengths $n$ may vary arbitrarily with $k$. Estimates
are uniform in $n$ and, for pointwise conclusions, the realized word.
Implicit constants may depend on the test and the fixed constants
in the hypotheses. Notation is local to this construction. In
particular $D$ is now an array of pilots, and $K$ below denotes
description length.
The large number of copies makes the cost of specifying $Y$ negligible
compared with the number of slots. The powers in $L,b$ will allow us
to resolve a single dimension step of relative size $1/(100m)$.

In the field of $2^\ell$ elements choose $2^b$ disjoint ordered lists
of $L$ distinct elements, one list for each $b$-bit index $j$.
There is room since $2^\ell\ge 2^bL$. All choices here can be made by
finite search, using a fixed binary basis of the field over $\mathbb F_2$.

A pilot is a vector of $L$ field elements, hence has $P$ bits.
Interpret the vector as the coefficients of a polynomial of degree
less than $L$. Its reading with parameters $(s,a,u,c,j)$, where
$c\in\{1,\ldots,q\}$, is the whole vector when $c=1$. Otherwise it is
the list of evaluations at the first $r(s,a,u)$ elements of list $j$.
By the Vandermonde determinant, evaluations at up to $L$ distinct
points are linearly independent as forms on the coefficients. The
partial dimensions are between $0.30L$ and $0.31L$. Thus for a given
pilot the row spaces of two partial readings with different indices
intersect only at zero, and four with distinct indices span the full
dual space.

In each slot $(s,a)$ a letter contains two pilots $D_{s,a},E_{s,a}$
and two pairs of controls $(C_{s,a},J_{s,a})$ and
$(C'_{s,a},J'_{s,a})$ in the alphabets of $c,j$. Read $D_{s,a}$ with
view $U$ and the first controls, and $E_{s,a}$ with view $U_s$ and
the second controls. Write $X,Z$ for the respective lists of readings.
With all tuples ordered and all variable lengths recoverable from
the metadata, the two table pairs are
\begin{equation}\label{eq:pilot-pairs}
       D\ \longleftrightarrow\ E,\qquad
       (Y,C,J,X)\ \longleftrightarrow\ (Y,C',J',Z).
\end{equation}
The joint evaluation is injective. In particular the entire $Y$ occurs
on both sides of the second pair. Write
\[
           H_0=dtP,\qquad K_0=k+dt(P+\log q+b).
\]
At length $n$ use the same symbols for the arrays, with $N=ndt$ slots.
Write $\mathsf U,\mathsf V$ for the total lengths in bits of $X,Z$
respectively, counting only the measurements. They are the sums of
the field dimensions times $\ell$.

\begin{proposition}\label{prop:pilot}
For the two symmetric pairs \eqref{eq:pilot-pairs}, if the test admits a
perfect finite action, then its table alphabet is nonempty and its
rate $R$ exceeds $K_0-1/8$ whenever
$2^k>2z$ and $(1-2z/2^k)^8>1/2$.
If every finite action fails the test on at least a fixed positive
fraction of points, then for all sufficiently large $k$ the
alphabet is empty or $R<K_0-1$.
\end{proposition}

\subsection{Completeness}\label{subsec:pilot-complete}
Take a perfect action on $n$ points with right action denoted by $iw$.
We may use disjoint copies to make $n$ divisible by any prescribed integer.
Join $i$ to $iw$ whenever $w$ is tested and $iw\ne i$. The maximum degree
is at most $2z$, since each word acts by a permutation. Greedily assign
the strings $T(i)$ so adjacent points have different strings. There are
at least $(2^k-2z)^n$ assignments. Put $Y_w(i)=T(iw)$, giving exactly
the required return bits. Choose all $D,C,J$ freely. At $(i,s,a)$
copy the input pilot and controls from $(is,s,a)$ to the output side.
This permutes the slots and transports all readings because
$U_s(i)=U(is)$. In each pair the two columns determine one another
on the resulting family, with $\mathsf U=\mathsf V$ on every member.
The log size per letter is at least $K_0+\log(1-2z/2^k)$.

\subsection{Descriptions and a common pair of pilots}
We record a stronger soundness statement for later use. An arrow on
arrays means determination of a whole column by a function on the
family. All asymptotic statements keep the initial test fixed.

\begin{lemma}\label{lem:pilot-rigidity}
Suppose that along an unbounded sequence of $k$ there are lengths
$n\ge1$ and families of words on this alphabet of log size at least
$n(K_0-3)$ satisfying
\[
 D\longleftrightarrow E,\qquad
 (Y,C,J,X)\longrightarrow(Y,C',J',Z),\qquad
 |\mathsf U-\mathsf V|=O(nk^3)
\]
on every member. Then there are finite actions with failure fractions
tending to zero. The same conclusion holds with the last condition
replaced by the reverse arrow for the second pair.
\end{lemma}

This lemma gives the soundness assertion of Proposition~\ref{prop:pilot}.
Indeed a rate at least $K_0-1$ gives some family of log size at least
$n(K_0-2)$ with both arrows for each pair.

Following the description and rounding method of
\cite[Sections 6.2--6.4]{Peng}, we use plain conditional Kolmogorov
complexity $K$ with one fixed universal machine. The common auxiliary
data include the parameters, encodings, family and its determination
functions. They are fixed before choosing the realized pilots.
The programs do not receive those pilots as additional data.
In particular, when a pilot value is subsequently fixed, the
determination functions still act on the \emph{original} family.

For our strings, of length polynomial in $NP$, we use
\begin{equation}\label{eq:pilot-chain}
 K(x,y\mid w)=K(x\mid w)+K(y\mid x,w)+O(\log(NP+2)).
\end{equation}
For the upper bound concatenate two programs with their lengths.
For the other bound let $a_0=K(x,y\mid w)$ and run all programs of length
at most $a_0$ in parallel to enumerate distinct pairs. If the fibre
of $x$ in this enumeration has size in $[2^j,2^{j+1})$, identify $x$
by its index among first coordinates whose fibres reach $2^j$,
then $y$ by its index in that fibre. The indices cost at most
$a_0+1-j$ and $j+1$ bits. The lengths and the parameters $a_0,j$ cost
$O(\log(NP+2))$ bits. This argument is uniform in the common data.
Here $\log(NP+2)=O(nk)$.

\begin{lemma}\label{lem:pilot-fibre}
Suppose that along such a sequence of $k,n$ there are fixed arrays
$D,E$ with
\[
                  K(D),K(E)\ge NP-O(nk)
\]
and a law on legal words with these pilots such that
\begin{align}
 H(Y,C,J)&\ge nk+N(\log q+b)-o(nk), \label{eq:pilot-fibre}\\
 K(X\mid Z)+K(Z\mid X)&=O(N\ell) \label{eq:pilot-match}
\end{align}
with the second bound uniform on the support. Here $H$ denotes entropy
in bits. Then there are finite
actions with failure fractions tending to zero.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:pilot-rigidity} from Lemma~\ref{lem:pilot-fibre}]
The triple $(Y,C,J)$ and $D$ determine a word, since the input readings
can be computed and the two given functions recover $E,C',J'$.
The same holds with $E$ in place of $D$. There are at most $2^{NP}$
pilot pairs on the family and at most $2^{c_0nk+N(\log q+b)}$ words per
pair. Discard pairs with fewer than $2^{nk+N(\log q+b)-4n}$ words.
This loses at most a fraction $2^{-n}$ of the family. There are fewer
than $2^{NP-(c_0+4)nk+1}$ arrays of either kind violating the complexity
lower bound with constant $c_0+4$. By the bound on words per pair,
discarding these loses at most a further fraction $2^{2-5nk+3n}$.
For large $k$ fix a surviving pair and use the uniform law on its whole
original fibre. This gives \eqref{eq:pilot-fibre}.

Giving $Y,C,J$ literally costs $O(N\ell)$ and permits recovery of $Z$
from $X$ by the forward arrow. With the reverse arrow, giving $Y,C',J'$
works in the other direction. In the length-bounded case use
\[
     K(X)\le\mathsf U+O(N\ell),\qquad K(Z)\ge\mathsf V-O(N\ell).
\]
Indeed the output measurement is specified by $Y,C',J'$. Complete its
independent linear forms to a basis, giving the remaining $NP-\mathsf V$
bits to recover $E$. Now \eqref{eq:pilot-chain} gives
\[
 K(X\mid Z)\le K(Z\mid X)+\mathsf U-\mathsf V+O(N\ell)=O(N\ell),
\]
since $nk^3=O(N\ell)$. This proves \eqref{eq:pilot-match}.
\end{proof}

\subsection{Calculus of measured subspaces}\label{subsec:pilot-calculus}
We now work under the hypotheses of Lemma~\ref{lem:pilot-fibre}.
The pilots stay fixed throughout. Probabilities and entropies refer to
the law in that lemma. Subadditivity and the literal costs of the
controls in \eqref{eq:pilot-fibre} give
\begin{equation}\label{eq:pilot-controls}
 \begin{split}
     N\log q-H(C)&=O(nk),\\
     Nb-H(J\mid A,B)&=O(nk+N),
 \end{split}
\end{equation}
where $A$ consists of the input slots with $C=1$ and $B$ of the output
slots with $C'=1$. For the second inequality, $A$ is known from $C$,
so $H(Y,C,J)\le c_0 nk+N\log q+N+H(J\mid A,B)$.

A measurement on $D$ is a subspace $S$ of the dual of its $NL$ field
coordinates. Denote the evaluations on $D$ of an ordered basis by
$S(D)$ and put $\|S\|=\ell\dim S$, the bit length. Use the analogous
notation on $E$. We use the spaces defining $X,Z$, full readings on
specified subsets of slots, and boundedly many sums and intersections
of these spaces. A specification costs $O(N\ell)$ bits. Indeed we can
give masks, views and controls and regenerate all bases by elimination.
Changing from an original list of independent forms to a canonical
basis, or back, costs at most that specification. Completion to a full
basis gives
\begin{equation}\label{eq:pilot-dimension}
       \|S\|-O(N\ell)\le K(S(D))\le\|S\|+O(N\ell).
\end{equation}
This uses the complexity lower bound on $D$, and holds on $E$ as well.

For an input and output space $S,Q$ set
\[
  \rho(S,Q)=K(S(D)\mid Q(E))+K(Q(E)\mid S(D)).
\]
We call this the cost of matching them. Their bit lengths differ by
at most $\rho(S,Q)+O(N\ell)$ by \eqref{eq:pilot-dimension}.
The spaces from any one word are matched at cost $O(N\ell)$ by
\eqref{eq:pilot-match}. For two such pairs of spaces, with arbitrary
costs $\rho_1,\rho_2$, we have
\begin{equation}\label{eq:pilot-lattice}
 \rho(S_1\star S_2,Q_1\star Q_2)
      \le \rho_1+\rho_2+O(N\ell),\qquad \star\in\{+,\cap\}.
\end{equation}
For the sum, use the two programs and combine the answers.
For the intersection choose a basis of $S_1\cap S_2$ and extend it in
each $S_i$. Write $a$ for the common values and $b_1,b_2$ for the
additional values. The combined basis vectors are linearly independent.
For any target string $x$ of the lengths used here,
\[
\begin{aligned}
 K(x\mid a)
 &\le K(x\mid a,b_1)+K(x\mid a,b_2)\\
 &\quad+ K(b_1\mid a)+K(b_2\mid a)-K(b_1,b_2\mid a)+O(N\ell).
\end{aligned}
\]
Indeed expand the conditional complexities of $(x,b_i)$ given $a$
in the two orders by \eqref{eq:pilot-chain}. Use
$K(b_1,b_2\mid a,x)\le K(b_1\mid a,x)+K(b_2\mid a,x)+O(N\ell)$
and drop the nonnegative term $K(x\mid a,b_1,b_2)$.
The second line is $O(N\ell)$ by the literal upper bounds and by
completing the combined basis to describe $D$. Take $x$ to be the
output intersection values. Either output list recovers these, so the
first line costs at most the two forward programs plus $O(N\ell)$.
Reverse the roles for the other direction. This proves
\eqref{eq:pilot-lattice}, including when the two pairs come from
different words on the same pilots.

\subsection{Locating the full readings}
Let $\Omega$ be the set of $N$ slots, with separate input and output
copies. For subsets $I,J_0$ of the two copies, write
\[
    \partial(I,J_0)=K(D_I\mid E_{J_0})+K(E_{J_0}\mid D_I).
\]
This is the matching cost for full readings on these subsets with the
coordinate bases. We claim
\begin{equation}\label{eq:pilot-isolate}
            \mathbb E\,\partial(A,B)=O(NP m^{-8/3}).
\end{equation}

Fix a value of $(A,B)$ of positive probability. Draw four independent
words conditionally on this value. Let $\alpha=\alpha(A,B)$ be the
expected fraction of slots at which at least two of their four input
indices $J$ coincide. For a random $b$-bit string with largest atom
$p_*$ the entropy is at most $1+(1-p_*)b$, by recording membership
in this atom first. The probability of equality of two draws is at
most $p_*$. Summing over the six pairs and using subadditivity in
\eqref{eq:pilot-controls} gives $\mathbb E\alpha=O(1/b)$, since $nk=O(N)$.

Take the sum of the four input spaces and that of the four output
spaces. The conditional mean input deficit in bits from $NP$ is at most
$\alpha NP$ by interpolation in every slot with four distinct indices.
By \eqref{eq:pilot-lattice} the conditional mean output deficit is
at most $\alpha NP+O(N\ell)$. At an output slot $i\notin B$ with all
four output indices identical, all four lists are prefixes of one
list, even when the four views differ. Their combined dimension is
at most $0.31L$. With $p_{ij}=\Pr[J'_i=j\mid A,B]$ this gives
\[
       \frac{1}{N}\sum_{i\notin B}\sum_j p_{ij}^4
              =O(\alpha+1/L).
\]
H\"older's inequality gives $\sum_j p_{ij}^2\le(\sum_j p_{ij}^4)^{1/3}$.
Thus two independent conditional draws have an expected fraction
$O((\alpha+1/L)^{1/3})$ of all slots with an output coincidence outside
$B$, by concavity. On the input side the corresponding fraction is
at most $\alpha$.

Now choose two draws with total exceptional count at most its mean.
Intersect their two input spaces and their two output spaces.
On $A$ the input intersection is full. Off $A$ it vanishes except
at the exceptional slots, since the two partial readings there use
disjoint point lists whenever their indices differ. The same assertions
hold on the output side with $B$. These spaces split as direct sums
over the slots. To pass from either full-slot list to the other, send
the extra intersection values on its own exceptional slots, apply
\eqref{eq:pilot-lattice}, and restrict to the requested slots. We obtain
\[
    \partial(A,B)\le O\big(N\ell+NP(\alpha+1/L)^{1/3}\big).
\]
Averaging and using $b=m^{20}$ and $L=100m^8$ proves
\eqref{eq:pilot-isolate}. In particular the event
\begin{equation}\label{eq:pilot-keep}
           \mathcal G=\{\partial(A,B)\le NP/m^2\}
\end{equation}
has probability $1-O(m^{-2/3})$.

\subsection{One permutation for the sparse masks}
We give the rounding step quantitatively, since the density of the
full readings tends to zero.

\begin{lemma}\label{lem:pilot-rounding}
There is a permutation $\pi$ from output slots to input slots, fixed
on the fibre, such that
\[
            |B\triangle\pi^{-1}(A)|=O(Nk^{-8})
\]
for every mask pair in $\mathcal G$.
\end{lemma}

\begin{proof}
Couple $C$ with independent uniform symbols from $\{1,\ldots,q\}$.
In slot order, couple its next conditional law given its past maximally
to a fresh uniform symbol. The relative entropy from uniform adds
over these conditional laws. By Pinsker's inequality, Cauchy--Schwarz,
and \eqref{eq:pilot-controls}, the expected number of mismatches is
$O(\sqrt{Nnk})=O(N k^{-19/2})$. In particular $A$ couples with a
set of independent inclusion probability $1/q$ with this error.
Keep $B$ with its conditional law given $A$.

Start with a uniform subset $G$ of the input slots. Assign each member
independently and uniformly to one of $q/2$ parts. Each part has the
required independent $1/q$ law. Couple each to a pair $(A,B)$ as above.
Take unions on each side. To describe the output union from the input
union, give all masks and run the separate programs, and conversely.
Correct the input union to $G$ at a cost of at most $P$ per discrepant
slot in each direction, plus the masks. Thus for some random output
set $G'$,
\[
 \mathbb E\,\partial(G,G')
  =O\big(qN\ell+qNPm^{-8/3}+qNP k^{-19/2}\big)=O(NP k^{-8}).
\]
Here we used \eqref{eq:pilot-isolate} without conditioning on retention.
The union estimate charges the $q/2$ descriptions directly. It only
uses the marginal laws of the parts.

For a prescribed $F$, use the four uniform sets
\[
             G,\qquad G\triangle F,\qquad G^c,\qquad (G\triangle F)^c .
\]
Couple each to an output set as just described.
Intersect the first and fourth, and the second
and third, then take their union. This gives $F$ on the input side.
By \eqref{eq:pilot-lattice} the expected cost is $O(NP k^{-8})$.
Thus a minimum-cost image $\phi(F)$ satisfies this bound uniformly
for every $F$. There is no computability requirement on $\phi$.

For any two possible images $I_1,I_2$ one has
\begin{equation}\label{eq:pilot-unique}
 P|I_1\triangle I_2|\le
       \partial(F,I_1)+\partial(F,I_2)+O(N\ell).
\end{equation}
Indeed omit $E_{I_1\setminus I_2}$ in a description of $E$ and
recover it via $D_F$ from $E_{I_2}$. This costs the two programs of
lengths $K(D_F\mid E_{I_2})$ and $K(E_{I_1}\mid D_F)$ plus overhead.
Reversing the indices uses the other two terms in the stated sum.
The pilot deficiency and mask costs are absorbed in the error.
Similarly $P\big||F|-|I_1|\big|\le\partial(F,I_1)+O(N\ell)$.
It follows from \eqref{eq:pilot-lattice} and \eqref{eq:pilot-unique}
that $\phi$ preserves cardinality, union and intersection to within
$O(N k^{-8})$ errors uniformly, measuring set errors by symmetric
difference. For instance $\phi(F_1)\cap\phi(F_2)$ and
$\phi(F_1\cap F_2)$ are both low-cost images of $F_1\cap F_2$.
Applying these estimates to a set and its complement gives complement
preservation and hence symmetric difference preservation to the same
order.

Identify sets with binary vectors. Write $f_i(F)$ for the $i$th bit
of $\phi(F)$. For two independent uniform inputs $G,H$, let
$\epsilon_i$ be the probability of an addition error at $i$.
Then $\sum_i\epsilon_i=O(Nk^{-8})$. Put $g_i=(-1)^{f_i}$.
For the Walsh coefficients
$\widehat g_i(S)=\mathbb E[g_i(G)(-1)^{|S\cap G|}]$,
orthogonality and Parseval give
\[
 1-2\epsilon_i
  =\mathbb E\,g_i(G)g_i(H)g_i(G+H)
  =\sum_S\widehat g_i(S)^3\le\max_S\widehat g_i(S).
\]
Consequently some parity $p_i$ disagrees with $f_i$ on a fraction
at most $\epsilon_i$ of inputs. For any fixed $F$, a disagreement
there forces an addition error on $(F,G)$ or a disagreement at $G$
or $F+G$. Summing over $i$ and averaging over $G$ gives the uniform
bound $O(Nk^{-8})$ on the number of disagreements at $F$.

The parity map also preserves intersections up to this uniform error.
A parity involving at least two coordinates violates
$p_i(G\cap H)=p_i(G)p_i(H)$ with probability at least $1/4$.
Indeed the difference over $\mathbb F_2$ is a nonzero bilinear form,
which is nonzero as a linear functional of $H$ for at least half the
values of $G$. Thus there are only $O(Nk^{-8})$ such parities.
Testing the full set bounds the number of empty parities by the same
order. Replace those two kinds arbitrarily by single-coordinate maps.
The resulting address map misses only $O(Nk^{-8})$ inputs, by testing
cardinality preservation on the complement of its image. Redirect
repeated addresses to obtain a permutation $\pi$ with
$|\phi(F)\triangle\pi^{-1}(F)|=O(Nk^{-8})$ uniformly.
Apply \eqref{eq:pilot-unique} to $\phi(A)$ and $B$ and use
\eqref{eq:pilot-keep} to finish.
\end{proof}

\subsection{Cancelling the errors and recovering the action}
\begin{proof}[Proof of Lemma~\ref{lem:pilot-fibre}]
Fix the permutation of Lemma~\ref{lem:pilot-rounding}. We first find
many witness masks with exactly the same error. Write $\nu$ for the
product law with inclusion probability $1/q$ on the input slots.
By data processing from \eqref{eq:pilot-controls},
the relative entropy of the law of $A$ from $\nu$ is
$O(nk)=O(Nk^{-19})$. The bound still holds under conditioning on
$\mathcal G$. Indeed the chain rule, applied to $A$ and the indicator
of $\mathcal G$, gives
\[
 \Pr(\mathcal G)\operatorname{KL}(\mathcal L(A\mid\mathcal G)\,\|\,\nu)
 \le \operatorname{KL}(\mathcal L(A)\,\|\,\nu)+1
\]
because the indicator has at most one bit of entropy. Here $\mathcal L(A)$ and $\mathcal L(A\mid\mathcal G)$
denote the law of $A$ and its conditional law given $\mathcal G$, and $\Pr(\mathcal G)$ tends to one.
On that event the error set
$B\triangle\pi^{-1}(A)$ has entropy $O(N k^{-8}\log k)=o(N/q)$
by binary entropy concavity. The chain rule for relative entropy
therefore gives some common value of the error set for which the
conditional law of $A$ has divergence $o(N/q)$ from $\nu$.
Use its support as witness masks, with the corresponding $B$.
For any two witness pairs we have the exact identity
\begin{equation}\label{eq:pilot-cancellation}
           B\triangle\widetilde B=\pi^{-1}(A\triangle\widetilde A).
\end{equation}

For every fixed $\epsilon>0$ and \emph{any} set $F$ of at least
$\epsilon N$ input slots, some class of witnesses agreeing off $F$
has log cardinality $\Omega(\epsilon N/q)$. Indeed the chain rule
first revealing the exterior gives some conditional law inside $F$
of divergence $o(N/q)$ from $\nu$ restricted to these coordinates.
If its support has size $s_0$, then
\[
      o(N/q)\ \ge\ |F|\log(1/(1-1/q))-\log s_0
\]
by the maximum atom of the product law. This argument applies to
each $F$ using the same witness family.

Now return to \emph{any} word of the original fibre support.
Let $u_j,v_i$ be the input and output measurement dimensions in bits
at its slots. Intersect this word's measurement spaces with the
full-slot spaces of any witness pair. By
\eqref{eq:pilot-match}, \eqref{eq:pilot-lattice},
\eqref{eq:pilot-dimension} and \eqref{eq:pilot-keep},
\[
         \left|\sum_{j\in A}u_j-\sum_{i\in B}v_i\right|
                =O(NP/m^2+N\ell).
\]
This holds also for $(\widetilde A,\widetilde B)$ and for the two
intersections $(A\cap\widetilde A,B\cap\widetilde B)$ by a further
application of \eqref{eq:pilot-lattice}. Add the two signed differences
and subtract twice the third. By \eqref{eq:pilot-cancellation},
\begin{equation}\label{eq:pilot-rank-test}
       \left|\sum_{j\in A\triangle\widetilde A}
                    (u_j-v_{\pi^{-1}(j)})\right|=O(NP/m^2+N\ell).
\end{equation}
Only dimensions have been combined by inclusion and exclusion.
The argument needs no description of a complementary measurement
from its partner.

Take $F=\{j:u_j>v_{\pi^{-1}(j)}\}$. Two witnesses agreeing off $F$
have their entire symmetric difference in $F$. Each strict rank step
is at least $m^7\ell=P/(100m)$, including a step to the full rank.
Thus \eqref{eq:pilot-rank-test} bounds their distance by $O(N/m)$.
Every class agreeing off $F$ is contained in a Hamming ball about one
of its members and has log size $O(N\log(m)/m)=o(N/q)$, by the
binary entropy bound on ball size. Hence $|F|=o(N)$. Applying the
same argument to the opposite inequality gives
\begin{equation}\label{eq:pilot-ranks}
                  \#\{i:v_i\ne u_{\pi(i)}\}=o(N)
\end{equation}
uniformly over the original support. In particular the coarser error
in Lemma~\ref{lem:pilot-rounding} has disappeared before division by
the rank step.

Under the original law, $\mathbb E|A|=o(N)$ by the coupling in
Lemma~\ref{lem:pilot-rounding}. At an output slot with agreeing ranks
and input outside $A$, both readings are partial. Their dimensions
identify the same generator, copy index and view by injectivity of
$i(s,a,u)$. For each positive generator $s$ fix one copy index with
$o(n)$ expected exceptions, by averaging \eqref{eq:pilot-ranks} and
the full-slot count over the $t$ indices, since $d$ is fixed.
Keep each assignment of $\pi$ from this output copy into its matching
input copy. This partial injection of positions is fixed on the fibre.
Complete it to a permutation $P_s$ of the $n$ positions. We have
\begin{equation}\label{eq:pilot-shift}
         Y_{sw}(i)=Y_w(P_s(i))\qquad(w\in W_h)
\end{equation}
simultaneously except at $o(n)$ expected positions for each $s$.

Use $P_s^{-1}$ for the negative letter. To read a reduced word
$s^{-1}w$ of length at most $h$, apply \eqref{eq:pilot-shift} at
$P_s^{-1}(i)$ with continuation $s^{-1}w$. This gives
$Y_{s^{-1}w}(i)=Y_w(P_s^{-1}(i))$ with the same error bound.
Successively removing first letters therefore recovers $Y_w(i)$
as $T(iw)$ for $w\in W_h$, except at $o(n)$ expected positions
for each word. Each prefix acts by a permutation, and the lengths
are bounded. Equation~\eqref{eq:pilot-shift} recovers the additional
displays on $sW_h$ too. The whole tuple is now specified from $T$
by a bounded number of $n$-bit exception masks and $k$ bits per
exception, since the permutations are fixed for this law. Hence
$H(Y\mid T)=o(nk)$. But \eqref{eq:pilot-fibre} gives
$H(Y)\ge nk-o(nk)$ by the literal control lengths. It follows that
$H(T)\ge nk-o(nk)$.

For each tested word, the expected number of positions with
$iw\ne i$ and $T(iw)=T(i)$ is $o(n)$. Indeed for each realization
a directed cut retains at least a quarter of these arrows from one
side to the other, by putting each point independently on either side with probability $1/2$.
Their targets are distinct and disjoint from their sources. Recording
the source mask in $n$ bits allows omission of all target strings in
an encoding of $T$, as the permutation is fixed. The entropy bound
gives the assertion. Thus the displayed and actual return bits agree
except at $o(n)$ expected positions over the finite test list.
Every displayed tuple is legal, so the resulting actions have
failure fractions tending to zero.
\end{proof}

\section{Three players}\label{sec:three}

We first prove the three-player assertion. In the game from this section
two players enforce mutual determination of the pilot arrays $D,E$.
The third sees the left column of the second pair of
Section~\ref{sec:pilot} and has to supply the right column.
This gives only one direction of determination. To use
Lemma~\ref{lem:pilot-rigidity} we must control the difference
$\mathsf V-\mathsf U$ between the two measurement lengths in bits.
We give the third player additional question bits whose number depends
on this difference. Too few bits reduce the number of winning questions.
An excess of bits forces the third player to specify more independent
measurements of $E$ than were provided on $D$.

\subsection{The game}
Use the notation of Section~\ref{sec:pilot}, including $P=L\ell$,
$H_0=dtP$ and $K_0=k+dt(P+\log q+b)$. Let $r=k^4$ denote the grouping size.
One round of the game represents $r$ letters. The first player receives
all their input pilots and the second receives all their output pilots,
in order. They have to guess each other's entire lists.

The third player's core question and core answer are the two columns
just described, each for all $r$ letters. In particular both include the
same list of displays $Y$. They carry their respective controls and the
measurements specified by those controls and displays. Write $u,v$ for
the bit lengths of the measurement portions alone of the core question
and answer. They lie between $0$ and $rH_0$. The third question also
contains a nonnegative integer $p$ and an arbitrary binary string of
length $p$. The verifier requires
\begin{equation}\label{eq:padding}
 p=rH_0+\left\lfloor\frac{v-u}{k^2}\right\rfloor.
\end{equation}
The third player must copy $p$ and the string into the answer.
There is no other condition on the string.
The verifier checks the guesses, legality and agreement of displays,
all formats, and all specified measurements against the pilots actually
sent to the first two players.

Use injective binary encodings into a common cube of dimension $Q$
large enough for all questions and answers. This is effective since
$p\le 2rH_0$. Reject unused encodings. The padding string in
\eqref{eq:padding} is part of the question, with a unique encoding
for each choice of its bits. Sample the three questions uniformly and
independently on their full cubes. Use identical bit positions for the
two pilot lists and fixed positions for all fields of the third
player. In particular pad each slot's reading to $L$ field elements
with zeros and pad the free string to $2rH_0$ bits with zeros after
its declared end. The controls and displays specify the reading
lengths. With $c_0$ as in Section~\ref{sec:pilot}, we can take
\[
 Q=r\big(c_0k+dt(\log q+b)+3H_0\big)+
       \lceil\log(2rH_0+1)\rceil ,
\]
using the last term for $p$. This counts the displays, controls,
padded readings, free string with its zero extension, and length.
The verifier requires zeros in all unused bit positions of the
first two players' questions and answers.

At $j$ rounds write $n=rj$ and $N=ndt$. Let $M_j$ be the maximum
number of winning joint question strings. If the letter alphabet is
nonempty, even the identity strategies win somewhere. Use the same
legal display throughout, zero pilots, all controls equal on the two
sides with all slots read in full, and $p=rH_0$.
For each strategy class under consideration define
\[
 W=\sup_{j\ge1}\frac{\log M_j}{rj}.
\]
There are $2^{3Qj}$ equiprobable joint question strings. Thus the
exponent in bits per round is $3Q-rW$.

\subsection{Counting in the two cases}
If a perfect finite action exists, use the construction of
Section~\ref{subsec:pilot-complete}, repeating the action to make $n$
divisible by $r$. More precisely use $r$ identical copies and put
copy number $i$ in place $i$ of every group of $r$ letters. The
permutation of slots may cross round boundaries but always preserves
the place within a group. The two total
measurement lengths agree. Summing \eqref{eq:padding} gives at least
$nH_0-j$ free bits. All their choices work by copying them. On the
honest family each response map is a partial bijection. The first two
maps permute pilot slots in opposite directions. The third leaves the
displays and padding unchanged and permutes all controls and readings
by a fixed slot permutation including each zero extension. Hence each
map extends to a bijection of the entire question cube at length $j$.
In fact the fixed slot permutation preserves the generator and replica
as well as the place. Each bit position can use its own permutation
of rounds, copying all fixed zero positions.
Distinct honest words and choices give distinct joint questions since
these contain $D,E,Y,C,J$ and the padding, and the remaining data are
determined by the honest construction. Thus for the effective large
$k$ of that section with $1/r\le 1/8$,
\begin{equation}\label{eq:three-yes}
 W\ge H_0+K_0+\log(1-2z/2^k)-1/r>H_0+K_0-1/4.
\end{equation}

Now fix a nonhalting input. Suppose that $W\ge H_0+K_0-1$ for
unbounded such $k$ with nonempty alphabets. Take a deterministic
strategy winning on at least $2^{n(H_0+K_0-2)}$ joint questions.
Repeat this strategy in independent blocks as necessary to make $n$
arbitrarily large at each fixed $k$. On the winning questions $D$ and
$E$ determine each other by the first two strategies.

Fix a most frequent list of the $j$ padding lengths among winners.
This costs at most $j\log(2rH_0+1)=O(jk)=o(n)$ bits in the logarithm
of the count, using the parameters of Section~\ref{sec:pilot} at the
fixed action test. Put
\[
 a=\sum p-nH_0,\qquad \mathsf U=\sum u,\qquad \mathsf V=\sum v .
\]
The latter two sums may still vary. Every remaining winner satisfies
\begin{equation}\label{eq:pad-difference}
 k^2a\le\mathsf V-\mathsf U< k^2(a+j).
\end{equation}
Fix also the most frequent list of actual padding strings.
There are at most $2^{nH_0+a}$ choices. The resulting family
$\mathcal F$ has
\begin{equation}\label{eq:pad-count}
 \log|\mathcal F|\ge n(K_0-2)-a-o(n).
\end{equation}
We regard it as a family of words by unpacking the questions and
the third player's answer. This is injective since the padding is fixed.
The first pair satisfies both dependencies, and the input column of
the second pair determines its output column.

At fixed $Y,C,J$, the input pilot array $D$ determines everything, so
there are at most $2^{NP}$ winners. For a second bound, fix the input
measurements, with at most $2^{\mathsf U}$ possibilities since their
length is fixed at these data. This fixes the whole third question and
therefore the entire third answer, including the output controls.
The specified output measurements impose $\mathsf V$ independent bit
conditions on $E$ by full row rank in the separate slots.
There are at most $2^{NP-\mathsf V}$ choices of $E$, each determining
$D$. By \eqref{eq:pad-difference} the total number at fixed $Y,C,J$
is at most $2^{NP-k^2a}$. In particular there is no factor for guessing
the output controls.

Recall that $c_0=|\mathcal W|$ is the number of displayed words per letter, fixed by the
test. The logarithm of the number of settings of $Y,C,J$ is at most
$c_0nk+N(\log q+b)$. Using the smaller of the two bounds above
in \eqref{eq:pad-count} gives
\[
 \max\{-a,(k^2-1)a\}\le(c_0-1)nk+2n+o(n).
\]
Thus $\max\{a,0\}=O(n/k)$ and $|a|=O(nk)$.
Equations~\eqref{eq:pad-count} and \eqref{eq:pad-difference} give
$\log|\mathcal F|\ge n(K_0-3)$ and
$|\mathsf U-\mathsf V|=O(nk^3)$ throughout the family.
Lemma~\ref{lem:pilot-rigidity} rules this out.

\subsection{Decision}
Consequently $W<H_0+K_0-1$ on this input at all sufficiently large
admissible parameters with nonempty alphabet. An exponent algorithm
of fixed additive error at most an integer $B$ would estimate $W$
to within $B/r$. Search the effective parameters with $B/r\le1/8$.
An empty alphabet, or an estimate below $H_0+K_0-1/2$, certifies
nonhalting by \eqref{eq:three-yes}. Every nonhalting machine would
eventually be certified. Running this search alongside the machine
would decide halting, a contradiction. The lower bound used only
permutations of rounds at each bit position. The upper bound allowed
arbitrary functions. Thus the conclusion holds for all three classes of
strategies.

\subsection{A restricted two-player consequence}\label{subsec:two}
Delete the second player and use the answer of the first in place of
the deleted question $E$. Require the first player's strategy on
whole strings to be a bijection. This is a restriction on the strategy
space, independent of the verifier. The verifier checks the formats,
including the unique encodings of $D$ and $E$, as before.

For fixed strategies of the two surviving players, insert the deleted
player with strategy inverse to the first. The winning question strings
are in one-to-one correspondence under insertion of $E$. Conversely
a bijective first strategy in the three-player game loses no wins if
the second strategy is replaced by its inverse. Therefore the optimum
winning counts agree exactly, whether or not the last player must also
use a bijection. The same argument works if both players can only
permute rounds separately at each bit position, since this class is
closed under inversion. The exponent is now $2Q-rW$ with $W$ for the
corresponding restricted optimum. The same decision argument applies.
It requires injectivity of the first strategy and leaves the unrestricted
two-player case unresolved.

In fact this particular deletion gives a trivial unrestricted value.
Call a joint question feasible if some answers win. On every feasible
question the first player can output an all-zero pilot array $E$.
The remaining player sees the displays, input controls, readings and
padding. These determine $u$ and the allowable output lengths via
\eqref{eq:padding}. That player can choose any compatible output
controls by finite search and answer with zero measurements, copying
the displays and padding. Feasibility guarantees that such controls
exist, and that the input checks pass. Thus the unrestricted value at
length $j$ is exactly the $j$th power of the one-round feasibility
probability.

\section{A permutation of the joint question set}\label{sec:permutation}

In this section every joint question will have exactly one accepting
answer, and applying the resulting map four times will give the identity.
We first construct a four-player game. By keeping track of individual
bits in its strategies we will obtain the one-bit case as well.

\subsection{Guessing a partner's column}
Consider two pairs of tables as in Definition~\ref{def:tables}, with
nonempty alphabet $\mathcal A$, rate $R$ and maximum family sizes $M_n$.
Encode each side of pair $i$ injectively into a common cube of
dimension $b_i$, for $i=1,2$. The four encoded values specify a
joint question $x$. Let $A$ be the image of $\mathcal A$ and let
$\sigma$ swap the two entries within each pair. There are
$N=2^{2b_1+2b_2}$ joint questions in the full product of the cubes.

An intermediate game samples $x$ uniformly from this product.
It requires $x\in A$ and the answer $\sigma x$. Its value and base are
\begin{equation}\label{eq:valid-base}
             v_n^0=M_n/N^n,\qquad \lambda_0=2^R/N.
\end{equation}
Indeed every winning question string specifies a unique word by
injectivity. Each player sees one column and supplies its partner, so
the winning words form an allowed family. Conversely on any allowed
family each pair of columns specifies a partial bijection in each
direction. Extend these to inverse bijections between the whole cubes
of strings to win on every corresponding joint question string.
In particular $1/N\le\lambda_0\le1$. Put $v_0^0=1$.

\subsection{Removing the validity requirement}
Since $N$ is a power of two, $p=2+\log N$ is an integer.
Set $D_*=(4N)^p$. Give the two players of the first table pair
additional independent uniform symbols $z_1,z_2$ in the same cube
of size $D_*$. Require the answer
\[
 F(x,z_1,z_2)=(\sigma x,\tau_x(z_1,z_2)),\qquad
 \tau_x=
 \begin{cases}
     \mathrm{id}&x\in A,\\
     \mathrm{swap}&x\notin A .
 \end{cases}
\]
The square of $F$ fixes $x$ and either swaps the two extra symbols or
fixes them, depending only on $x$. Thus $F^4=\mathrm{id}$, whether or
not $\sigma A=A$.

Let $\lambda$ be the base for this game. We claim that
\begin{equation}\label{eq:interpolate}
    \lambda_0\le\lambda\le\lambda_0^{1-1/p}+\frac{1}{4N},
    \qquad 0\le\log\lambda-\log\lambda_0<2.
\end{equation}
For the lower bound play as in \eqref{eq:valid-base}, copying both
extra symbols. This uses only bijections. For the upper bound fix any
strategies and a set $I$ of $u$ positions. Let $E_I$ be the event of
winning everywhere with exactly $I$ the set of positions outside $A$.

First fix all extra questions and the original questions on $I$.
On the other positions, the original components of the answers
are functions of the respective players' remaining original questions.
The event requires validity and swap success there. Thus
$\Pr(E_I)\le v_{n-u}^0\le\lambda_0^{n-u}$.
Second, fix the entire original question string and all extra questions
of the first of these two players. This player's extra answers on $I$ must equal
$u$ independent uniform symbols of the second of these two players. Hence
$\Pr(E_I)\le D_*^{-u}$. These are separate bounds on the same event.
Taking their weighted geometric mean and summing over $I$ gives
\[
    v_n\le \sum_{u=0}^n\binom nu
              \lambda_0^{(n-u)(1-1/p)} D_*^{-u/p}
         =\big(\lambda_0^{1-1/p}+(4N)^{-1}\big)^n .
\]
Dividing the base bound by $\lambda_0$ gives a ratio at most
$N^{1/p}(1+1/4)$, proving \eqref{eq:interpolate}.

To equalize the four alphabet sizes, append independent fair bits to
the shorter questions and require those bits to be copied. This
preserves $F^4=\mathrm{id}$. Copying gives the same lower bound.
For the upper bound fix all added bits, leaving ordinary strategies
for the preceding game on its original inputs. In particular the
bounds hold also if the enlarged strategies must be bijections.

\subsection{Amplifying the separation}
Apply this construction to the tables of Section~\ref{sec:pilot},
grouping $a$ successive letters into one new letter beforehand.
Each new column is the ordered tuple of its $a$ old columns. At length
$n$ this is precisely the original table problem at length $an$.
Thus its rate is $aR$, where from now on $R$ denotes the original rate.
Indeed the normalized log sizes converge, also along the multiples of
$a$. A perfect action can be repeated to a multiple of $a$, so the
lower bound from Section~\ref{subsec:pilot-complete} still applies with
the same factor $a$.

Write $G$ for the resulting game.
Use $N$ for the product of the four question sizes after grouping and
before adjoining extra symbols. On a halting input the constructed
game has
\begin{equation}\label{eq:halting-perm}
              \log N-E(G) > a(K_0-1/8).
\end{equation}
On a nonhalting input, for all sufficiently large $k$ with
nonempty alphabet, Proposition~\ref{prop:pilot} and
\eqref{eq:interpolate} give
\begin{equation}\label{eq:nonhalting-perm}
              \log N-E(G) < a(K_0-1)+2 .
\end{equation}
Both estimates hold for unrestricted and bijective strategies.
The next argument extends them to permutations of rounds at
individual bit positions.

\subsection{One bit per player}\label{subsec:binary}
Choose the encodings explicitly. For the pilot columns take the
individual bits of every slot in a fixed order. For the second pair
use the display bits, the fixed-length binary representations of each
slot's controls and the bits of each reading, padding it \emph{in that
slot} by zeros to $L$ field elements. The display and controls specify
its actual length on each side, so the encoding is injective.
For the grouped game concatenate the encodings, keeping distinct
positions for the $a$ letters. The identity strategies win on some
input whenever the alphabet is nonempty. Choose a legal display,
both pilots zero in each slot, and identical controls selecting full
readings. Then $x\in A$ and $\sigma x=x$.

Now split each of the four players, including the extra and equalizing
bits, into one player per bit. A player sees one question bit and
returns the corresponding bit of the answer. Use the same $F$ on the
full joint cube. This preserves the predicate and independence of
questions. Any strategy after splitting can be run before splitting,
so \eqref{eq:nonhalting-perm} still holds.

For \eqref{eq:halting-perm} use a disjoint union of $a$ copies of one
perfect action. Order the grouped letters so each place within a
group refers to one fixed copy. All generators now preserve this
place. In the honest construction, at any fixed place, generator and
replica, the output pilot and controls are obtained from the input
ones by permuting the rounds. The same is true of every bit of the
padded reading, since the transported views agree. The display bits
are unchanged. Consequently the partner swap on this family can be
played by each individual bit player just permuting its own string
of bits, with the inverse permutation on the other side. Extra and
equalizing bits are copied. The honest count therefore survives
splitting, even with these bijective strategies.

\subsection{Decision}
Given an integer bound $B\ge0$ on the proposed additive error, set
$a=8(B+2)$. Search the effective parameters of
Proposition~\ref{prop:pilot}. An empty alphabet certifies nonhalting.
Otherwise compute the proposed estimate $\widehat E$ and declare
nonhalting if
\[
                  (\log N-\widehat E)/a<K_0-1/2 .
\]
Equation~\eqref{eq:halting-perm} precludes this on a halting input.
Equation~\eqref{eq:nonhalting-perm} guarantees eventual detection on
a nonhalting input. As in Section~\ref{sec:three}, running the machine
in parallel gives a contradiction. This proves both permutation
assertions of Theorem~\ref{thm:main}.

\subsection{Counting labelings with one reversible gate}
We spell out the consequence for permutations of rounds in the binary
case. Consider an explicit permutation $F$ of $\{0,1\}^m$ with
$F^4=\mathrm{id}$ and a fixed point. At each of $n$ vertices put one
copy of $F$. For each color $i=1,\ldots,m$, connect outgoing ports to
incoming ports of color $i$ by any bijection. Loops and parallel edges
are allowed. A binary edge labeling is legal if the outgoing vector
at each vertex is $F$ of the incoming vector. Let $Z_n(F)$ be the
maximum number of legal labelings over these wirings.

\begin{corollary}\label{cor:gates}
No algorithm approximates
$\sup_{n\ge1}n^{-1}\log Z_n(F)$ to within any fixed finite additive
error on this class of gates.
\end{corollary}
\begin{proof}
For each wiring, write the incoming vectors as the questions in $n$
rounds. Each outgoing bit is wired to an incoming bit of the same
color, so the answers are exactly permutations of rounds, one per
player. Conversely every such collection of permutations gives a
wiring. The incoming vectors specify all edge labels. Thus
$Z_n(F)2^{-mn}$ is the optimal success probability with these
strategies, and the quantity in the corollary equals $m$ minus the
corresponding exponent. The binary assertion applies.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}